\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem,xcolor,tikz,needspace}
\definecolor{navy}{HTML}{173755}
\definecolor{teal}{HTML}{00665E}
\definecolor{rust}{HTML}{924420}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={An EPTAS for Dynamic Storage Allocation}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\up}[1]{\left\lceil #1\right\rceil}
\newcommand{\poly}{\operatorname{poly}}
\setlist{nosep,leftmargin=1.5em}
\allowdisplaybreaks[1]
\hypersetup{pdfauthor={Rajiv Raman},bookmarksnumbered=true,
  pdfsubject={Approximation algorithms for offline dynamic storage allocation},
  pdfkeywords={dynamic storage allocation, interval graphs, approximation schemes, packing}}
\title{An EPTAS for Dynamic Storage Allocation}
\author{Rajiv Raman}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
\noindent
In offline dynamic storage allocation, each job needs a contiguous
block of memory at a fixed address throughout a prescribed time
interval. We give an efficient polynomial-time approximation scheme
for minimizing the memory required. For every $0<\varepsilon\le 1$,
our deterministic algorithm uses at most
$(1+\varepsilon)$ times the optimum height in
$f(1/\varepsilon)N^{O(1)}$ bit operations, where $N$ is the binary
input length. Heights may be arbitrary positive rationals and
lifetimes may overlap or contain one another.

The main step is to bound the number of memory tracks needed to
describe a near-optimal allocation solely in terms of $\varepsilon$.
We allow a track to be subdivided during some time intervals and
shared by small jobs during others. In the proof, we temporarily
split certain long jobs at time boundaries. Erasing their placements
releases capacity for jobs deeper in a tree of time intervals.
We bound the total load displaced along a path and recover one
choice per job. A dynamic program searches over the original jobs
and enforces compatibility between nested tracks.
\end{abstract}

\section{Introduction}

A job $j$ requests $h_j$ consecutive units of memory during a prescribed
lifetime $I_j=[s_j,t_j)$. Given all requests in advance, we must choose
a bottom address $y_j\ge 0$ for each job. Its block $[y_j,y_j+h_j)$
stays fixed throughout $I_j$, and jobs with intersecting lifetimes
must have disjoint blocks. Equivalently, we may slide the rectangles
$I_j\times [0,h_j)$ vertically to pack them in a strip. The objective
in \emph{dynamic storage allocation} (DSA) is to minimize the height
$\max_j(y_j+h_j)$ of the strip. Denote this minimum by $\OPT$.

We consider $n\ge 1$ jobs with nonempty lifetimes and positive heights.
All endpoints and heights are rational. We write $N$ for the binary
input length, including the rational accuracy parameter when supplied
as input.

\begin{thm}[EPTAS]\label{thm:eptas}
For every $0<\varepsilon\le 1$, a deterministic algorithm for dynamic
storage allocation returns a packing of height at most
$(1+\varepsilon)\OPT$ in $f(1/\varepsilon)N^{O(1)}$ bit operations,
where the exponent of $N$ is absolute and
\[
 f(x)\le \exp\!\bigl(\exp\!\bigl(\exp(O(x^2\log(2x)))\bigr)\bigr).
\]
For integer heights the algorithm can return integer addresses.
\end{thm}

The theorem gives an efficient polynomial-time approximation scheme
(EPTAS) without restrictions on the height ratio or on nesting of
lifetimes. In particular, it answers Khan's question about a
polynomial-time approximation with ratio strictly below
two~\cite[Problem~1.1.8]{fga}.

\subsection{Sharing memory between large and small jobs}

The peak load
\[
 L=\max_t\sum_{j:\,t\in I_j} h_j
\]
is a lower bound on $\OPT$. For equal heights, assigning a free row
whenever a job starts attains $L$. For unequal heights, the free
space can be scattered among several gaps. Even for heights in
$\{1,2\}$, deciding feasibility is NP-complete by a result of
Stockmeyer proved by Lee, Palsberg and Pereira~\cite[Section~8]{lee}.
This also rules out a fully polynomial-time approximation scheme
unless $\mathrm{P}=\mathrm{NP}$~\cite{jansen}. Indeed, flooring all
addresses preserves feasibility for integer heights. On these
instances $\OPT\le 2n$, so taking $\varepsilon=1/(4n)$ and flooring
would recover the optimum.

Buchsbaum, Karloff, Kenyon, Reingold and Thorup~\cite{bkkrt,bkkrtj}
showed that if the largest height $h_{\max}$ is $o(L)$, then the
jobs fit in height $(1+o(1))L$. Their general
$(2+\varepsilon)$-approximation separates large jobs from small jobs.
This separation alone can cost a factor of two. Consider a job of
height one on $[0,1)$ and $m$ jobs of height $1/m$ on $[1,2)$.
Each family needs height one, and the two families together also
fit in height one. In general the activity of the two families can
alternate many times. A small job may have to keep its address
through many changes of the large jobs.

To allow reuse, we divide memory into intervals called \emph{tracks}.
A large job reserves a consecutive block of tracks. Several small jobs
can share a track when it is free of reservations
(Figure~\ref{fig:tracks}). We first bound their aggregate load on
the track and only later find their individual addresses.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.92cm,y=.82cm,font=\small]
\draw[->,navy] (-.08,-.15) -- (10.8,-.15) node[right]{time};
\draw[->,navy] (-.12,-.1) -- (-.12,4.65) node[above]{address};
\fill[teal!4] (0,0) rectangle (10.3,2);
\fill[navy!4] (0,2) rectangle (10.3,4);
\foreach \yy in {0.5,1,1.5,3}
  \draw[black!43,thin] (0,\yy) -- (10.3,\yy);
\foreach \yy in {0,2,4} \draw[navy] (0,\yy) -- (10.3,\yy);
\filldraw[draw=navy,fill=navy!19] (.42,1) rectangle (3.45,3);
\node[navy,align=center] at (1.94,2) {one reservation\\across two bands};
\filldraw[draw=navy,fill=navy!19] (7.12,.5) rectangle (9.8,2);
\node[navy] at (8.46,1.25) {reservation};
\foreach \xx/\endx/\yy in {3.88/6.32/2.14,4.27/8.8/2.38,5.37/9.61/2.62,6.73/8.12/2.14,1.85/5.8/.14,6/9.45/.14,3.93/6.72/1.15}
  \filldraw[draw=teal,fill=teal!44] (\xx,\yy) rectangle (\endx,\yy+.13);
\node[teal] at (6.74,3.53) {jobs sharing one track};
\draw[->,teal] (6.74,3.24) -- (6.74,2.8);
\draw[<->] (10.57,2.02) -- (10.57,2.98) node[midway,right] {$p$};
\draw[<->] (10.57,1.01) -- (10.57,1.49) node[midway,right] {$p'$};
\end{tikzpicture}
\caption{Two bands drawn with different resolutions. A reservation excludes
every other live job on its tracks. Small jobs can use those same tracks
at other times. The ratio $p/p'$ and the job sizes are schematic.}
\label{fig:tracks}
\end{figure}

\subsection{Fixed and varying resolutions}

Jansen~\cite[Theorem~1]{jansen} gives a deterministic
quasipolynomial-time approximation scheme (QPTAS) for unrestricted
DSA. For fixed $\varepsilon$ its running time is
$N^{O(1)}(n+2)^{O_\varepsilon(1+\log\log(n+3))}$.
His algorithm chooses a separate resolution in each of logarithmically
many rows and rounds a fractional assignment of small jobs.
Theorem~\ref{thm:eptas} allows the resolution in the same part
of memory to vary with time. The number of possible tracks then
depends only on $\varepsilon$, and we can search for an integral
assignment with a polynomial exponent independent of $\varepsilon$.

For comparison, Section~\ref{sec:qptas} gives a short application of
the same search to a partition that stays fixed throughout time.
It illustrates why logarithmically many tracks arise naturally.
The running time in this simpler application has one more factor
of $\log\log n$ in the exponent of $n$ than Jansen's bound.

\begin{thm}[Fixed partition]\label{thm:qptas}
For every fixed $0<\varepsilon\le 1$, a deterministic algorithm using
$O_\varepsilon(\log(2n))$ disjoint tracks and a separate overflow
region packs all jobs in height at most $(1+\varepsilon)\OPT$ in time
\[
 N^{O(1)}\exp\!\left(O_\varepsilon\!\left(
 \log(2n)\,[\log\log(4n)]^2\right)\right).
\]
\end{thm}

\subsection{Proof outline}

\paragraph{The choice of scale.}
Normalize a trial height to one. On a grid of width $w$, rounding a
job's address block inward to whole cells loses less than $2w$.
For a job much taller than $w$, a small uniform stretch of the grid
recovers this loss. For jobs much smaller than $w$, the small-job
bound of Buchsbaum et al.\ turns a load bound in one cell into a
packing. Jobs between the two thresholds may have to go to a
separate overflow region.

To obtain the fixed partition, we choose a scale independently in each
band of memory. The expected intermediate load at a given time is
small. To control it simultaneously at all $O(n)$ relevant times,
the concentration argument uses $O_\varepsilon(\log(2n))$ independent
choices. The EPTAS replaces this global choice by many local ones.
It has to control two effects of cutting time. A job crossing a cut
still needs a single address, and the peak loads of jobs set aside
at successive cuts can accumulate.

\paragraph{How can long jobs keep one address?}
Mark a time and then the first subsequent time when less than
$\alpha$ units of the earlier load persist, where $\alpha=\Theta(\varepsilon)$.
At least $\alpha$ load persists throughout each intervening gap.
Recursing on jobs wholly inside the gaps gives depth at most
$1+1/\alpha$. Jobs meeting three or more marks have peak at most
$2\alpha$ at one level. Bounding the cost separately at every level
would lose the approximation guarantee.

For a small job meeting many marks we allow separate temporary
placements at the marks and on pieces of the gaps (Lemma~\ref{lem:record}).
We erase these placements before assigning the original jobs. At a node where
earlier erasures have released enough capacity, all its long small
jobs can use that capacity. Otherwise we send them to overflow.
In either case their temporary placements release capacity for the
children. Inequality~\eqref{eq:path} in Lemma~\ref{lem:reuse} says that along
a path, the available capacity grows by at least the load newly sent
to overflow, up to errors of small \emph{total} size.

\paragraph{How can the resolution change?}
In each band we cut time into intervals called epochs. Within an epoch
we cut again to control the total height of jobs in a selected family
that start or end inside a piece. A job outside that family that crosses
a cut complicates the choice of addresses. Adding all such jobs to
the family can force more cuts. Lemma~\ref{lem:stop} stops this
process at different rounds in different subbands. In any one band
and epoch, the lists of candidates for removal have bounded total
height. Thus a bounded number of representative slots suffices for
concentration, independently of $n$.

A second difficulty is that the occupied part of a cell may leave
a large gap. We sample the occupied set at the first slot of each
piece. If a cell of high density has a nearly empty subcell at a
prescribed finer scale, the sum of squared densities weighted by
cell width increases upon refinement. This sum is bounded. We can
therefore select a grid in each subband on which the cells with
such a gap at any sample have small total width. A bound on the
total height of jobs starting or ending within a piece extends this
conclusion to other slots, except on a small total width of cells.
This lets us share the dense cells and recurse in sparse ones.

\paragraph{How do we find the assignment?}
The proof uses the unknown packing to show that some assignment
to a bounded set of tracks exists. Section~\ref{sec:dp} searches for
one using a dynamic program on time intervals. Load inherited from
the left is nonincreasing and load inherited from the right is
nondecreasing. We encode where these functions change relative to
partitions determined by the input. Splitting at a time midpoint
bounds the depth, and a second split at a median change bounds the
number of changes inherited by a child. Each track and its subdivisions
are distinct resources. The search permits simultaneous load on
overlapping tracks only if at least one has low load. We remove
every shared job ever present at low shared load on its track.
A two-slot argument bounds the peak of these removals, even though
we remove jobs for their entire lifetimes.

\subsection{Related work}

\paragraph{Height minimization.}
Gergov~\cite{gergov} gave a polynomial-time algorithm of height at most
$3L$ (see also~\cite[p.~557]{bkkrt}).
The small-job theorem of Buchsbaum et al.~\cite[Theorem~16]{bkkrt}
gives an upper bound of $(1+O(\xi))L+O(h_{\max}/\xi^6)$ for maximum
height $h_{\max}$ and small $\xi>0$. At the other end of the size
range, their Theorem~12 gives a PTAS when
$h_{\min}/L=\Omega(\log\log n/\log n)$. Their Theorem~19 combines
the two techniques. For $x=h_{\max}/L$, Jansen~\cite[Theorem~3]{jansen}
gives a sharper small-job bound of
$L(1+O(x^{1/4}\sqrt{\log(2/x)}))$. The bound of Buchsbaum et al.\
suffices for our use within individual tracks.
For proper interval families, in which no
lifetime strictly contains another, factor-two algorithms are known
from work of Confessore, Dell'Olmo and Giordani~\cite{confessore}
and Shalom~\cite{shalom}. Our schemes cover this case with unrestricted
heights.

\paragraph{Related objectives.}
The storage allocation problem on a path fixes capacities and allows
one to choose a maximum-profit subset of the requests. M\"omke and
Wiese~\cite{mw} gave a $(63/32+\varepsilon)$-approximation for uniform
capacities. Jansen~\cite{jansensap} reports a
$(5/3+\varepsilon)$-approximation for that case.
Even if all requests fit, a profit guarantee allows some
to be rejected. For DSA we must give every request an address.

\paragraph{Load profiles.}
Vector scheduling with time intervals assigns jobs to machines
and controls the load on several resources. Hwang~\cite{hwang} gives
an EPTAS for fixed numbers of machines and resources. We adapt the
midpoint and median cuts used by Hwang, who credits Grandoni,
M\"omke and Wiese~\cite{gmw} for the median cut. Here each job can
reserve a consecutive block of resources, and we must respect geometric
conflicts between overlapping resources. We bound the number of
possible positions of load changes separately in each subproblem.

\section{A bounded set of tracks}\label{sec:structure}

Suppose the jobs fit in a given trial height. Fix such a packing,
called the \emph{reference packing}, and measure heights in units of
the trial height, so that memory is $[0,1)$. Our aim is
Lemma~\ref{lem:reuse}. It gives each job one choice from a bounded
set of tracks, apart from a family of small peak load that we pack
separately.

Two partitions of time enter this proof. The global tree of
Section~\ref{sec:marks} determines which jobs may be split into
temporary copies. Local partitions in Sections~\ref{sec:closure}
and~\ref{sec:onelevel} determine which memory cells may be subdivided.
We state what the local construction provides in Lemma~\ref{lem:record}
and use it to prove Lemma~\ref{lem:reuse} before giving the construction.
The algorithm in Section~\ref{sec:dp} needs only the resulting bound
on grid depth. It chooses its own time cuts.

\paragraph{Preliminaries.}
Replace time by elementary slots $1,\ldots,T$ with $T\le 2n$, processing
departures before arrivals at ties and taking slots only between distinct
endpoint times. A job is live on a consecutive, inclusive
range of slots. This preserves the conflict graph. The load of a family
$X$ at a slot $t$ is the sum $L_X(t)$ of its live heights.

From here on $I_j$ also denotes the inclusive range of live slots.
For a consecutive range $P$ write $\partial_P X$ for the total
height of the activity changes of $X$ at boundaries between adjacent
slots both in $P$. A job that starts and ends internally is counted
twice. In particular, $\partial_P X$ bounds the variation in load of
any fixed subset of $X$ between any two slots of $P$, and bounds the
total height of jobs of $X$ meeting $P$ without covering it.

We use two elementary observations about slots. First, for any family $X$
of total height $M$ and tolerance $\delta>0$ we can partition any
slot range into at most $1+2M/\delta$ consecutive pieces such that
the internal weight $\partial_P X$ of each piece $P$ is at most
$\delta$, counting both starts and ends. Give each boundary between
successive slots the weight of these changes and cut just before the
next slot whenever its boundary would make the running sum exceed
$\delta$. Restart the sum at zero. Each cut accounts for more than
$\delta$ in distinct boundaries, and the total weight is at most $2M$.
We call this the \emph{endpoint partition}.

\begin{lem}[Removing jobs that touch marked slots]\label{lem:repair}
If a family has load at most $b$ at every slot of a set $E$, the
subfamily of jobs meeting $E$ has peak at most $2b$.
\end{lem}
\begin{proof}
At a slot outside $E$ every live job in the subfamily must cover
the nearest slot of $E$ on the left or on the right, ignoring missing
sides. The two loads sum to at most $2b$.
\end{proof}

We also use the following consequence of Theorem~16 of Buchsbaum et
al.~\cite{bkkrt}. For each rational $0<\eta\le 1/20$ there is a
rational $0<\lambda=\lambda(\eta)\le\eta$ such that jobs of
peak load at most $B$ and maximum height at most $\lambda B$ can be
packed in height $(1+\eta)B$ in polynomial time. We include details of
the peak estimate and the implementation for rational heights in
Appendix~\ref{app:smalljobs}.

\paragraph{Parameters.}
Let $\alpha$ be the largest power of two at most $\varepsilon/100$, let
$D_0=\lceil 1/\alpha\rceil+1$ and put
$\tau=\alpha/(100D_0)$. Inward rounding of a reservation may lose
at most an $\alpha$ fraction of its height. Take the small-job
constant $\lambda\le\alpha$ for accuracy $\alpha$. A shared job on
a track of width $w$ must have height at most $\lambda w$.
The tracks at depth $k\ge 0$ are the dyadic cells
$[p2^{-k},(p+1)2^{-k})$ for $p=0,\ldots,2^k-1$.
These cells form the grid of width $2^{-k}$.
A job may share one cell or reserve a block of consecutive cells
on one grid.
At each slot, all reservations and distinct cells in shared use must
be disjoint, and the load sharing a cell must be at most its width.
We call these the track conditions.

\subsection{A tree of time intervals}\label{sec:marks}

The root is the entire slot line, with all jobs. Each node has an
interval $V$ and a family $X_V$ whose lifetimes lie in $V$. Mark the
first slot of $V$. After marking $s$, mark the first later slot $t$
at which the total height of jobs of $X_V$ covering both $s$ and $t$
is less than $\alpha$. If no such slot remains in $V$, use an
empty sentinel immediately after $V$ as the final mark and stop.
The nonempty open intervals of slots between consecutive marks are
called gaps. Assign to $P_V$ the jobs containing at least three marks,
and initially to $R_V$ those containing one or two.

Within each gap form the endpoint partition for $P_V$ at tolerance $\tau$.
Add to
$R_V$ every as yet unassigned job that crosses a piece boundary.
A job crosses a cut if it is live at the two adjacent slots. Recurse in each piece $U$ with the remaining jobs wholly
in $U$, omitting empty families. Jobs of $X_V$ passed on to children
are called future jobs at $V$. This entire tree is defined before
any spatial choices. In particular, the tree still includes jobs
given a track or set aside early in our construction.

\begin{lem}[The time tree]\label{lem:marks}
The tree has at most $D_0$ levels. At each node the following hold.
\begin{enumerate}[label=(\roman*)]
\item The peak of $P_V$ is at most $2\alpha$. In a child $U$ the
sum of heights of jobs of $P_V$ meeting $U$ but not covering $U$
is at most $\tau$.
\item Each gap has at most $1+\lceil 4/\tau\rceil$ pieces. The total
height of $R_V$ jobs meeting an interval containing $k$ marks is
$O_\tau(k+1)$. Each such job contains at most two marks.
\end{enumerate}
\end{lem}
\begin{proof}
For consecutive marks $s,t$, any job of $P_V$ meeting the closed
range $[s,t]$ covers the preceding mark and $s$, or $t$ and the next
mark. Indeed, an interval meeting $[s,t]$ and avoiding both
pairs could contain at most the two marks $s,t$. Ignore missing pairs. Each pair has common load less than
$\alpha$. Thus the total height of \emph{distinct} jobs of $P_V$
meeting the closed range is at most $2\alpha$, even when the gap
is empty. Endpoint weight in a gap is at most $4\alpha$. Each job
meeting but not covering a child contributes an internal endpoint.
This proves (i) and the piece count, since $\alpha\le 1$.

For (ii), charge jobs meeting the interval from outside to its two
endpoint slots. Each wholly internal job of $R_V$ contains a mark
or crosses one of the boundedly many cuts in one of at most $k+1$
gaps. The jobs charged to one slot or cut have total height at most one. Finally, throughout a nonempty
gap at least $\alpha$ height of jobs persists from its left mark
through the last gap slot. None of these jobs passes to the child.
Along any path these disjoint families are simultaneously live at
every slot of the last node. This bounds the number of edges by
$1/\alpha$.
\end{proof}

\subsection{What the spatial construction must provide}\label{sec:record}

Number levels from $1$ at the root. We will choose decreasing cutoffs
$b_i>0$. For each job of $P_V$ at level $i$ with $h_j\le b_i$ we
allow a temporary relaxation. Split the job into copies by intersecting
its lifetime with every singleton mark and every gap piece of $V$,
keeping the same address interval in the reference packing. Ignore
empty intersections. Denote the family of these original jobs at
$V$ by $S_V$. For $j\in S_V$ one may also record a single placement
for its whole lifetime and later restrict it to the same pieces.
The copies serve only as a record of available space. All other jobs
must receive one decision for their entire lifetime.

Call the jobs outside $\bigcup_V S_V$ ordinary jobs. Each job
belongs to at most one $S_V$, since jobs of $P_V$ never pass to a
child. At a slot the ordinary jobs and live copies therefore have
the same original blocks as the live input jobs.

\paragraph{An example of the two time scales.}
Consider the slots in Figure~\ref{fig:marks}. Four consecutive jobs
of height $\alpha$ suffice to determine all the marks. The two thin
jobs cross several of these marks and get temporary copies. A job
inside $[6,8]$ may have a decision made at the root, for example
if its height exceeds $b_1$. It is still included when the marks of
its child are determined. This distinction will let us use the same
tree for all choices of spatial resolution.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.79cm,y=.64cm,font=\small]
\fill[teal!9] (5,.3) rectangle (8,4.9);
\foreach \x in {0,4,8,12}{
  \fill[navy!10] (\x,.3) rectangle (\x+1,4.9);
}
\foreach \x in {0,...,15}{
  \draw[black!24,thin] (\x,.25)--(\x,.07);
}
\foreach \x in {1,...,15}{
  \node[anchor=north] at (\x-.5,.05){\x};
}
\draw[->,navy] (0,.25)--(15.5,.25);
\foreach \x/\y in {0/4,4/8,8/12,12/15}{
  \filldraw[navy,fill=navy!16] (\x+.035,4) rectangle (\y-.035,4.66);
  \node at ({(\x+\y)/2},4.33){$\alpha$};
}
\foreach \x/\y in {0/1,1/4,4/5,5/8,8/9,9/11}
  \filldraw[rust,fill=rust!25] (\x+.055,3) rectangle (\y-.055,3.38);
\foreach \x/\y in {4/5,5/8,8/9,9/12,12/13,13/14}
  \filldraw[rust,fill=rust!25] (\x+.055,2.2) rectangle (\y-.055,2.58);
\filldraw[teal,fill=teal!18] (5,1.0) rectangle (8,1.7);
\node[teal] at (6.5,1.35){future job};
\node[anchor=east,navy] at (0,4.33){$R_V$};
\node[anchor=east,rust] at (0,2.8){$S_V$};
\node[anchor=east,teal] at (0,1.35){$X_U$};
\end{tikzpicture}
\caption{The marked slots are $1,5,9,13$. The orange rows represent
jobs of height $b_1/2$ on $[1,11]$ and $[5,14]$. By~\eqref{eq:grid} their combined height is
$b_1\le\tau<\alpha$, and each gap has internal endpoint weight
at most $\tau$ from these jobs. One may add a very small
one-slot job at each slot to make all slot boundaries explicit.
The highlighted gap $U=[6,8]$ contains a future job. Horizontal
separations in an orange row indicate consecutive copies of one job.
Heights are schematic.}
\label{fig:marks}
\end{figure}

\Needspace{16\baselineskip}
\begin{lem}[Recording placements]\label{lem:record}
There are cutoffs $b_i$ and dyadic widths $w_i$ depending only on
$\alpha$, with $w_0=1$, $w_i\le w_{i-1}$ and
\[
             b_i\le \min\{\alpha w_{i-1},\,\lambda w_{i-1},
                                  \,\lambda\alpha\},
\]
for which the ordinary jobs and the copies replacing the jobs of
$\bigcup_V S_V$ have placements satisfying
the track conditions, except for the items set aside in (i). More precisely,
\begin{enumerate}[label=(\roman*)]
\item The total peak of all items set aside is at most $\alpha$,
and each has height at most $\lambda\alpha$. A copy set aside
counts only during its own lifetime.
\item Every reservation is inside the original address interval and
has width at least $(1-\alpha)h_j$. Every shared cell contains the
original address interval of its job or copy, whose height is at
most $\lambda\min\{w,\alpha\}$ for a cell of width $w$.
\item All grids have width at least $w_{D_0}$. Every retained
copy of a job in $S_V$ at level $i$ uses a grid of width at least $w_i$.
\end{enumerate}
\end{lem}

The proof is in Section~\ref{sec:onelevel}. The order of choices is essential. The cutoff at a
level can be arbitrarily small compared with all the earlier grid
widths. The grids chosen at that level can in turn be much finer than
its cutoff. We show first why this suffices to undo the relaxation.

\subsection{Reusing space across levels}\label{sec:reuse}

\Needspace{11\baselineskip}
\begin{lem}[One decision per original job]\label{lem:reuse}
Suppose the jobs fit in unit height. Under the conclusion of Lemma~\ref{lem:record},
the original jobs can be assigned to tracks using only dyadic grids
down to width $w_{D_0}$. The assignment satisfies the track conditions.
Every job makes one choice for its entire lifetime.
\begin{enumerate}[label=(\roman*)]
\item It reserves a block of width in $[(1-\alpha)h_j,h_j]$.
\item It shares a cell of width $w$ with $h_j\le\lambda\min\{w,\alpha\}$.
\item It goes to overflow with $h_j\le\lambda\alpha$.
\end{enumerate}
The overflow has peak at most $7\alpha+D_0\tau=7.01\alpha$.
\end{lem}
\begin{proof}
Freeze the recorded assignment. Delete all temporary copies, and
send the ordinary jobs set aside to overflow. At a node $V$ we have
available amounts of space on a collection of disjoint tracks. These
amounts are guaranteed throughout $V$. Initially the collection is
empty. Each amount comes from recorded copies at strict ancestors,
as illustrated in Figure~\ref{fig:reuse}.
A copy sharing a cell contributes its own height on that cell. A
reservation contributes the full widths of its constituent grid cells,
using the grid on which it was rounded. We aggregate contributions on the same cell.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.98cm,y=.70cm,font=\small]
\foreach \xx in {0,5.7}{
\draw[navy,->] (\xx,0)--(\xx+4.95,0);
\draw[teal,dashed] (\xx+1.1,.08)--(\xx+1.1,3.55);
\draw[teal,dashed] (\xx+3.8,.08)--(\xx+3.8,3.55);
\draw[teal,<->] (\xx+1.1,3.7)--(\xx+3.8,3.7)
 node[midway,fill=white] {child $U$};
}
\filldraw[navy,fill=navy!13] (.3,2.20) rectangle (4.55,2.95);
\filldraw[rust,fill=rust!15] (1.1,.61) rectangle (3.8,1.29);
\node[navy] at (2.43,2.57) {inherited space};
\node[rust] at (2.45,.95) {copy};
\filldraw[navy,fill=navy!13] (6,2.20) rectangle (10.25,2.95);
\filldraw[rust,fill=rust!28] (6.32,2.2) rectangle (9.86,2.88);
\node[rust] at (8.09,2.54) {original job};
\filldraw[teal,fill=teal!14] (6.8,.61) rectangle (9.5,1.29);
\node[teal] at (8.15,.95) {released space};
\node[anchor=north] at (2.45,-.15) {Recorded placements};
\node[anchor=north] at (8.15,-.15) {After placing the long job};
\end{tikzpicture}
\caption{The recorded copy on $U$ releases space throughout $U$.
The actual job (orange) uses a single earlier track even outside $U$. Its
maximum use on that track in $U$ is subtracted before recursing.}
\label{fig:reuse}
\end{figure}

\paragraph{Space guaranteed throughout a node.}
We distinguish the capacity created by erasing copies from the part
of that capacity still available. Let $\mathcal Q_V$ consist of
cells on which a positive contribution has been passed to $V$.
Keep such a cell even if all its capacity has been used. Write
$A_V(Q)$ for the sum of the original contributions on $Q$,
$c_V(Q)$ for the amount still available, and $a_V(Q,t)$ for the
actual load there at $t$ from reassigned strict ancestors. At the
root $\mathcal Q_V$ is empty. Maintain the following properties.
\begin{enumerate}[label=(\alph*)]
\item Every contribution comes from a distinct recorded use of
a cell by a copy covering \emph{all} of $V$. A reservation spanning
several cells contributes once on each. The cells in $\mathcal Q_V$
are pairwise disjoint.
\item Every reassigned ancestor job live in $V$ uses one of these
cells. For every $Q\in\mathcal Q_V$ and $t\in V$,
\[
  0\le c_V(Q),\qquad
  c_V(Q)+a_V(Q,t)\le A_V(Q).
\]
\end{enumerate}
These properties are enough even when ordinary jobs use the same
space. At any $t\in V$, all contributing copies occur together in
the frozen record. A cell supplied by a reservation is disjoint from
all ordinary uses. On a cell supplied by sharing, an ordinary job can
use the same shared cell, and the ordinary load there is at most
$|Q|-A_V(Q)$. No other ordinary placement can intersect $Q$ at $t$.
Thus the invariant permits additional load up to $c_V(Q)$ throughout
$V$. This is an assertion about shared \emph{load}. Individual addresses
within a shared cell will be found only once, after all choices.

\paragraph{Assigning $S_V$.}
Write $C_V=\sum_{Q\in\mathcal Q_V}c_V(Q)$. If $C_V<3\alpha$, send
all of $S_V$ to overflow. Otherwise, process $S_V$ in order of start
slot. Use any one cell with enough of its budget $c_V(Q)$ left at
the start, counting only previously processed jobs of $S_V$ live there.
Those jobs can only depart thereafter. At level $i$ each contributing
cell has width at least $w_{i-1}$ by Lemma~\ref{lem:record}(iii).
Consequently $h_j\le b_i\le\lambda\min\{|Q|,\alpha\}$.
If a job fits nowhere, the total available budget left is strictly
less than $b_i|\mathcal Q_V|\le b_i/w_{i-1}\le\alpha$.
But the jobs of $S_V$ already placed use at most $2\alpha$ at any
slot by Lemma~\ref{lem:marks}. This contradicts $C_V\ge3\alpha$.

\paragraph{Passing capacity to a child.}
Let $g_Q(t)$ be the load just assigned to $Q$ at $V$, zero if
$S_V$ went to overflow. For an edge $V\to U$, let $d_Q$ be the
contribution on $Q$ from the recorded copies of $S_V$ covering
all of $U$, excluding copies set aside. Include restrictions of
placements made early. This definition is independent of the choice
just made for $S_V$. Put
$\mathcal Q_U=\mathcal Q_V\cup\{Q:d_Q>0\}$, read missing entries
as zero, and set
\begin{equation}\label{eq:budget}
 A_U(Q)=A_V(Q)+d_Q,\qquad
 c_U(Q)=c_V(Q)-\max_{t\in U}g_Q(t)+d_Q .
\end{equation}
All old and new contributions coexist in the frozen record at every
slot of $U$. Different cells are disjoint and equal cells aggregate
only shared contributions. No copy is newly credited at two levels
because the $S_V$ are disjoint. Also $g_Q\le c_V(Q)$ and
$a_U(Q,t)=a_V(Q,t)+g_Q(t)$ on $U$, which proves (b).
This establishes the invariant. Choices in distinct children cannot
conflict since the children are disjoint in time.

\paragraph{Charging the loss only once.}
Fix a slot $t$ and follow the path of nodes containing $t$.
Write $s_V(t)$ for the load of $S_V$ at $t$, $x_V(t)$ for the
part sent to overflow by the threshold test, and $\ell_V(t)$ for
the load of its recorded copies set aside at $t$.
For an edge $V\to U$ on this path, put
\[
 p=\sum_{j\in S_V:\,U\subseteq I_j} h_j,\qquad
 q=\sum_{j\in S_V:\,\varnothing\ne I_j\cap U\ne U} h_j .
\]
Then $p\le s_V(t)\le p+q$ and $q\le\tau$. The division into copies
is precisely what lets each of the jobs counted in $p$ contribute
throughout $U$ from a single recorded placement. Hence
\[
             \sum_Q d_Q\ge (1-\alpha)p-\ell_V(t).
\]
If $S_V$ was assigned to cells, $\sum_Q\max_{u\in U}g_Q(u)\le p+q$.
Indeed, charge to each cell all jobs assigned to it that meet $U$.
Each job is charged once, even if the maxima occur at different slots.
If $S_V$ went to overflow the subtracted sum is zero and
$x_V(t)=s_V(t)\le p+q$. In either case~\eqref{eq:budget} yields
\begin{equation}\label{eq:path}
    C_U\ge C_V+x_V(t)-\tau-\ell_V(t)-\alpha s_V(t).
\end{equation}

Let $o(t)$ be the load of ordinary jobs set aside at $t$.
Lemma~\ref{lem:record}(i) gives $o(t)+\sum_V\ell_V(t)\le\alpha$.
Also $\sum_V s_V(t)\le1$ since the families are disjoint and
all jobs counted are live at $t$ in the unit-height packing.
Let $W$ be the last node on the path with $C_W<3\alpha$.
Such a node exists since the root starts with zero capacity.
Sum~\eqref{eq:path} over the edges down to $W$.
Writing $V\prec W$ for strict ancestors, we obtain
\[
 o(t)+\sum_{V\prec W} x_V(t)
 \le C_W+D_0\tau+
       \Bigl(o(t)+\sum_{V\prec W}\ell_V(t)\Bigr)
          +\alpha\sum_{V\prec W}s_V(t)
 < 5\alpha+D_0\tau .
\]
Node $W$ adds at most $2\alpha$ and later nodes add nothing.
Thus the overflow peak is at most $7\alpha+D_0\tau=7.01\alpha$.
Every job there is small
enough by Lemma~\ref{lem:record}(i) or the definition of $S_V$.
\end{proof}

\subsection{Separating jobs that cross time cuts}\label{sec:closure}

We turn to Lemma~\ref{lem:record}. Its main difficulty is that a
partition controlling the variation of a bounded family of jobs may
cut through many other lifetimes. Adding the jobs that cross the cuts
restores separation but may require further cuts. Repeating to closure
could take arbitrarily many rounds. The next lemma allows us to stop
after a bounded number of rounds. It uses a different stopping round
in different parts of memory.

Here and throughout, powers of two have integer exponents that may
be negative. Fix the following constants independently of the spatial scale.
Take $k=\lceil 2/\tau\rceil$, $\rho=\min\{\lambda,\tau\}$,
$\beta$ the largest power of two at most $\alpha\rho/32$, and put
\[
  \sigma=\tau\beta/4,\qquad
  \zeta=\frac{\tau\sigma}{k(1+4/\alpha)} .
\]
All height statements in the next lemma are in units in which the
current band has width one. An epoch is just a consecutive range of
slots.

\Needspace{17\baselineskip}
\begin{lem}[Stopping the refinement]\label{lem:stop}
Fix $M\ge1$. There are constants $M_1$ and $L_0$, depending only on
$M,\tau,\zeta$, with the following property. In a reference packing
inside one epoch and a unit band, suppose that the entire lifetime
of each job lies in the epoch and its block lies wholly in one of
$L\ge L_0$ equal subbands. The jobs consist of an initial family $Y_0$
of total height at most $M$ and future jobs.

One can set aside future jobs of peak at most $2\tau$ in the band,
and choose in each subband $b$ a family $Y(b)$ of retained jobs
and a partition $\mathcal P(b)$ of the epoch, such that
\begin{enumerate}[label=(\roman*)]
\item $Y(b)$ contains all initial jobs in $b$, has total height at
most $M_1$, and $|\mathcal P(b)|\le M_1$.
\item Each remaining job in $b$ outside $Y(b)$ lies in one piece
of $\mathcal P(b)$.
\item If $J_b(t)$ denotes the piece containing $t$ in subband $b$,
then, for every slot $t$,
\[
             \sum_b \partial_{J_b(t)}Y(b)\le k\zeta .
\]
\end{enumerate}
\end{lem}
\begin{proof}
First ignore the subband boundaries. Start with the endpoint
partition $\mathcal P_0$ for $Y_0$ at tolerance $\zeta$.
For $i=1,\ldots,k$ take $Z_i$ to consist of all jobs outside
$Y_{i-1}$ crossing a cut of $\mathcal P_{i-1}$. Put
$Y_i=Y_{i-1}\cup Z_i$. Form $\mathcal P_i$ by taking the endpoint
partition for $Y_i$ at tolerance $\zeta$ within each previous piece.
Empty lists are allowed. These lists and partitions are all fixed
before choosing any stopping rounds.

Write $H_i=\sum_{j\in Y_i}h_j$ and $p_i=|\mathcal P_i|$.
The $Z_i$ are pairwise disjoint. At a cut, all crossing jobs are
live at the slot just before it, so their total height is at most one.
The new cuts charge disjoint sets of internal boundaries. Hence
\[
        H_i\le H_{i-1}+p_{i-1}-1,\qquad
        p_i\le p_{i-1}+2H_i/\zeta .
\]
In particular we may take $M_1=U_k$ where
\[
 U_0=1+2M/\zeta,\qquad U_i=(2+4/\zeta)U_{i-1}.
\]
This bounds each $H_i,p_i$ and the total height of
$Z=\bigcup_{i=1}^k Z_i$, independently of $L$ and of the input size.

Choose $i_b$ uniformly and independently from $\{1,\ldots,k\}$ for
each subband $b$. In that subband set aside the jobs of $Z_{i_b}$,
take $Y(b)$ to be the restriction of $Y_{i_b-1}$ to $b$, and use
$\mathcal P(b)=\mathcal P_{i_b-1}$. In subband $b$, every job outside $Y(b)$ crossing a retained cut belongs to the list just set aside.
This proves (i) and (ii). Fix $t$. For a given round $i$ all subbands
with $i_b=i$ use the same piece $J$ at $t$. Their contributions in
(iii) sum to at most $\partial_J Y_{i-1}\le\zeta$, since the
restrictions to subbands are disjoint. Summing over the $k$ possible
rounds proves (iii) for every outcome.

For the loss bound, let $X_b(t)$ be the load set aside in $b$ at $t$.
These variables are independent for fixed $t$, with
$0\le X_b(t)\le 1/L$. By disjointness of the lists,
\[
       \mathbb E\sum_b X_b(t)=L_Z(t)/k\le 1/k\le\tau/2 .
\]
Fix an auxiliary endpoint partition for $Z$ at tolerance $\tau/2$.
Choose a representative in each piece, independently of the random
choices. For any outcome the discarded family is a subset of $Z$,
so its load changes by at most $\tau/2$ between any slot and its
representative. There are at most $1+4M_1/\tau$ representatives.
At each, Hoeffding's inequality bounds the probability of load above
$3\tau/2$ by $\exp(-2\tau^2 L)$. Choose $L_0$ to be a power of two
such that
\[
              (1+4M_1/\tau)\exp(-2\tau^2L_0)<1 .
\]
The union bound now gives one choice with loss at most $2\tau$ at
every slot. This argument is local to a single band and epoch. We
can choose successful outcomes separately for all such applications.
\end{proof}

\subsection{The spatial construction and proof of Lemma~\ref{lem:record}}\label{sec:onelevel}

The time tree is global. Within one node, different parts of memory
can have different time partitions and different resolutions.
We use the following order of choices so that the grid depth can
be computed without knowing the input packing.

\paragraph{Parameters fixed before processing any jobs.}
Let $G$ be the least power of two at least
$\max\{8/\tau,8/(\alpha\rho)\}$. Put
\[
   F=1+\lceil 4/\tau\rceil,\qquad
   M=10(G+3)(F+1),\qquad B=1/L_0,
\]
where $M_1,L_0$ are obtained from Lemma~\ref{lem:stop} for this $M$.
Define the integer
\begin{equation}\label{eq:resolution}
   J=2+\left\lceil \frac{M_1}{\tau B}
                        +\frac{4M_1}{\beta\tau^3}\right\rceil .
\end{equation}
Starting with $w_0=1$, set, for $1\le i\le D_0$,
\begin{equation}\label{eq:grid}
 b_i=w_{i-1}\min\{\lambda\alpha,\tau/(G L_0)\},\qquad
 s_i=2^{-\lceil\log_2(4/(\alpha b_i))\rceil},\qquad
 w_i=s_i\beta^{J-1}/G.
\end{equation}
At level $i$ we will choose local widths from
$\{s_i\beta^l:0\le l<J\}$ in the original unit-height memory.
We also allow reservations on a grid finer by a factor $G$.
Thus $w_i$ is a lower bound on every grid width used through this
level. All grids start at address zero. A smaller dyadic width
automatically refines a larger one.

\paragraph{Induction invariant.}
At level $i$, for each temporal node $V$ we partition its unprocessed
jobs among rectangles $I\times C$, with $I\subseteq V$ a slot
interval and $C$ a dyadic cell of width $H\ge w_{i-1}$.
We maintain the following assertions.
\begin{enumerate}[label=(\alph*)]
\item Each unprocessed job lies wholly in its rectangle, both in
time and in its original address block. Rectangles active at the
same slot have disjoint cells.
\item At each $t\in I$ every earlier shared cell in use at $t$
is disjoint from $C$.
\item At each $t\in I$ every earlier reservation active at $t$
intersects $C$ in a union of whole bands of width $H/G$, possibly empty.
\end{enumerate}
Earlier decisions already satisfy the track conditions.
Initially there is only the whole time line times $[0,1)$.

A future job may receive its recording decision early. It is thereafter
absent from the unprocessed sets, but still belongs to the original
time tree. If it belongs to $S_W$ at a later node $W$, restrict that
one decision to its copies at $W$. This includes a decision to set it
aside. At every slot of its lifetime exactly one restriction is live,
so neither the track conditions nor the loss change. The same convention
applies to a job of $S_V$ set aside before we form its copies.

\paragraph{Dividing a rectangle.}
Inside $I\times C$ use $G$ bands of width $H/G$, each split into
$L_0$ equal subbands. Since $s_i\le\alpha b_i/4\le H/(G L_0)$,
the $s_i$-grid refines every subband. For each unprocessed job with
$h_j>b_i$, reserve the part of its original block between the first
and last $s_i$-grid points in its closure. The loss of width is
less than $2s_i\le\alpha h_j$. This is a single decision even for
a job spanning many marks or bands.

Among the remaining jobs set aside those whose block crosses a
subband boundary in its interior, including boundaries between bands.
At a slot, at most one original block crosses any particular boundary.
The charge is therefore at most $G L_0 b_i\le\tau H$.
Every remaining job lies wholly in one subband.
Replace the remaining jobs of $S_V$ by the prescribed copies.
The only items left are these copies, jobs of $R_V$, and future jobs.
From now on at this level even a copy is indivisible.

\paragraph{Staggering time cuts.}
Number the marks in $I$ in order, starting at zero. Immediately
before mark $j$ cut time in band $j\bmod G$, numbering bands from
zero. The resulting nonempty parts of $I$ in a band are its epochs.
Set aside every remaining $R_V$ job crossing an epoch boundary in
its band. For a fixed slot $t$, a removed job live at $t$ contains
the mark immediately after its cut. Since it contains at most two
marks, this mark is among $t$ itself if marked and the two nearest
marks on each side. These at most five marks specify at most five
bands. The simultaneous charge is at most $5H/G\le\tau H$.
Future jobs contain no marks. Each copy is confined to a singleton
mark or to part of a gap. Thus every remaining item lies wholly in
one epoch of its band.

\paragraph{Why the initial family has bounded total height.}
For the rest of this rectangle's construction measure all heights
and widths locally in units of $H/G$. In particular a subband has
width $B$ and the local starting grid has width $s_iG/H$.
In a band and epoch take the remaining $R_V$ jobs and copies as $Y_0$.
There are at most $G+1$ marks and at most $G+2$ gaps meeting the
epoch. Each such gap contains at most $F$ pieces of the time tree.
Charge each $R_V$ job to a mark it contains or to an internal gap
cut it crosses. Jobs charged to a common mark or cut have total
height at most one. Copies on a singleton mark also cost at most
one. For a fixed gap piece, the original job of every copy there
contains at least one of the two marks bounding the gap. Charge the
copy at such a mark, using the \emph{original} packing in this band,
even if the mark lies outside the epoch. One original job contributes
at most one copy on the given piece, so the cost per piece is at most
two. Altogether
\[
 \sum_{j\in Y_0}h_j\le 2(G+1)+(G+2)(F-1)+2(G+2)F\le M .
\]
This bound is independent of the subband count, which justifies the
order of choices in~\eqref{eq:resolution}--\eqref{eq:grid}.

Apply Lemma~\ref{lem:stop}. It sets aside future jobs of peak at
most $2\tau$ in band units. Fix a subband $b$, abbreviate $Y(b)$
to $Y$, and call the parts of $\mathcal P(b)$ the \emph{local pieces}.
They can cut through jobs of $Y$. Every other retained job is a
future job contained in one local piece.

\paragraph{One resolution for the entire subband and epoch.}
At the first slot of each local piece sample the indicator $f$ of the
union of original address blocks of the live jobs of $Y$. There are
at most $M_1$ samples. Write $f_Q$ for the average on $Q$. For a
candidate width $w=(s_iG/H)\beta^l$, call a $w$-cell $Q$ irregular
if, for some sample, $f_Q\ge\tau$ but some aligned subcell of width
$\beta w$ has average below $\tau/2$ for that sample. All other
$w$-cells are regular. Choose a width satisfying both
\begin{equation}\label{eq:choices}
 \sum_{Q\ {\rm irregular}} |Q|\le\tau B,\qquad
 \sum_{j\in Y:\,\rho w<h_j<2w/\alpha} h_j\le\tau B .
\end{equation}

To see that one exists, the open height ranges for consecutive
candidates are disjoint, since $2\beta/\alpha<\rho$. Thus at most
$M_1/(\tau B)$ choices violate the second inequality.
For a sample $f$ consider $E_w(f)=\sum_{|Q|=w}|Q|f_Q^2$ on the
subband. It lies in $[0,B]$. Its increase on going to width $\beta w$
is exactly
\[
 E_{\beta w}(f)-E_w(f)
   =\sum_{|Q|=w}\ \sum_{\substack{R\subseteq Q\\ |R|=\beta w}}
                      |R|(f_R-f_Q)^2 .
\]
Every irregular $Q$ supplies at least $\beta |Q|\tau^2/4$ for a
witnessing sample. Thus a violation of the first inequality gives
an increase greater than $\beta\tau^3 B/4$ summed over samples.
The increases telescope to at most $M_1 B$. At most
$4M_1/(\beta\tau^3)$ choices violate the first inequality. By
\eqref{eq:resolution} one of the first $J-1$ choices succeeds,
leaving a further width for the comparison. Keep this $w$ fixed
throughout the epoch.

\paragraph{Which cells can be subdivided?}
For a local piece $P$ and a cell $Q$, let $v_P(Q)$ be the sum
of $|A_j\cap Q|$ over all activity changes of $Y$ internal to $P$,
where $A_j$ is the original address interval in band units. Count
both changes if the job starts and ends internally. Then
$\sum_Q v_P(Q)=\partial_P Y$. The occupied length in any subset
of $Q$ changes by at most $v_P(Q)$ between the sample and any slot
of $P$.

Call $Q$ unstable on $P$ if $v_P(Q)>\sigma w$. By
Lemma~\ref{lem:stop}(iii), at any slot the sum of the widths of all
unstable cells in the band, each with its own subband's resolution
and current piece, is at most $k\zeta/\sigma$. Among stable cells,
call $Q$ dense if it is regular and the sample for $P$ has
$f_Q\ge\tau$. Call the remaining stable cells sparse, including
all stable irregular cells.

In a dense cell each aligned subcell of width $\beta w$ retains
occupied length at least $(\tau\beta/2-\sigma)w>0$ throughout $P$.
Every interval of length $2\beta w$ in $Q$ contains such an aligned
subcell. Hence no interval of that length can be free of $Y$ at any
slot of $P$. This is a statement about the original packing. The
argument still counts jobs of $Y$ that we later set aside.

\paragraph{Decisions for $Y$.}
Use one decision throughout each item's lifetime, regardless of
the number of local pieces it meets.
\begin{enumerate}[label=(\roman*)]
\item For $h_j\ge2w/\alpha$ round the block inward to the
$w$-grid, losing at most $2w\le\alpha h_j$. Set aside items with
$\rho w<h_j<2w/\alpha$ at cost at most $\tau B$
by~\eqref{eq:choices}.
\item For $h_j\le\rho w$ set aside items crossing a cell boundary
in their interior or contained in an irregular cell. At a slot this
costs at most $(B/w)\rho w+\tau B$ by original disjointness
and~\eqref{eq:choices}.
\item In each regular cell set aside every remaining tiny item
meeting a piece on which the cell is sparse. At every such slot,
the original occupied length of $Y$ in $Q$ is at most
$(\tau+\sigma)w$, since the sample density was below $\tau$.
By Lemma~\ref{lem:repair} applied to the tiny items contained in $Q$,
the charge at any slot is at most $2(\tau+\sigma)w$.
The remaining tiny items share their $w$-cell throughout their
lifetimes, including any unstable pieces they meet.
\end{enumerate}

\paragraph{Decisions for future jobs outside $Y$.}
These are local to a single piece. For $h_j\ge 2w/\alpha$ round
inward to the $w$-grid as above. Of the smaller jobs, set aside
those meeting an unstable cell in positive length. At a fixed slot,
the blocks of all such live jobs lie in the union of the current
unstable cells extended on each side by $2w/\alpha$. This uses
the fact that an item's whole lifetime is in the same piece.
Disjointness in the original packing bounds the cost across the
band by $(1+4/\alpha)k\zeta/\sigma=\tau$.
For the remaining jobs proceed as follows.
\begin{enumerate}[label=(\roman*)]
\item If $h_j>\rho w$, the block cannot lie wholly in a dense cell
or contain a dense cell, since $2\beta<\rho$ and the block is free
of $Y$ when live. It can meet dense cells only at its ends, in
length less than $2\beta w$ at each end. Trim these ends and
round the rest inward to the grid of width $w/G$. The total loss is at most
\[
        4\beta w+2w/G \le (\tfrac18+\tfrac14)\alpha\rho w<\alpha h_j.
\]
This leaves a single nonempty reservation in sparse cells.
\item If $h_j\le\rho w$, set the job aside if it crosses a cell
boundary, costing at most $\rho B$ per subband at a slot. A job
contained in a dense cell shares it. A job contained in a sparse
cell is passed to the next level.
\end{enumerate}

\paragraph{Verifying the induction.}
For each sparse cell $Q$ on a local piece $P$ and each temporal
child $U$ of $V$, the new rectangle is $(P\cap U)\times Q$,
omitting empty families. A passed job lies in a unique $U$ by the
time tree and a unique $P$ by Lemma~\ref{lem:stop}(ii).
Thus no passing step splits a lifetime. The new cells have original
width at least $w_i$ and the rectangles satisfy (a).

Fix a slot. The cells shared at this level are disjoint from one
another unless identical. On each, the demands are from disjoint
original blocks contained in it, and so sum to at most its width.
All satisfy $h_j\le\rho w\le\lambda w$ in band units, and their
original heights are at most $b_i\le\lambda\alpha$. No cell in
shared use meets an earlier shared cell by (b). A cell passed down
is sparse throughout the new rectangle. In a regular cell, step (iii)
removed every tiny item of $Y$ meeting that sparse piece. In an
irregular cell, step (ii) already excluded all such sharing. Future
jobs outside $Y$ share only dense cells. Together with the inherited
disjointness, this proves (b) at the next level.

Reservations are mutually disjoint when live, since each is inside
its original block. An inherited reservation covers or misses a
whole current band by (c). A new reservation on the $s_i$-grid
covers or misses each local $w$-cell in original units, even across
epochs with different resolutions. A reservation on the local
$w$-grid is confined to that subband and epoch. In each case,
covering a whole cell rules out any simultaneously live job with
original block inside the cell. A reservation on the finer $w/G$-grid
is confined to its piece and lies only in sparse cells, so it
intersects no current shared cell. In a passed cell $Q$ such a
reservation covers a union of whole bands of width $|Q|/G$.
All coarser reservations cover or miss $Q$ altogether. This proves
(c) and compatibility with sharing, including when the resolution
changes at an epoch boundary.

\paragraph{Total loss.}
At a slot, the first two exclusions in a rectangle cost at most
$2\tau H$. In band units, summing the other charges over subbands
and using $\sum_b B=1$ gives
\[
 \underbrace{2\tau}_{\text{stopping}}
 +\underbrace{(2\tau+\rho)+2(\tau+\sigma)}_{\text{items of }Y}
 +\underbrace{\tau+\rho}_{\text{other jobs}}
 \le 10\tau .
\]
Converting back and summing over bands gives at most $12\tau H$ in
the rectangle. Active rectangles at a level have total width at most
one. Thus the peak set aside is at most $12D_0\tau\le\alpha$.
Every item set aside at level $i$ has original height at most
$b_i\le\lambda\alpha$. No future jobs remain at the last level.
Together with~\eqref{eq:grid} and the convention for early decisions
this proves Lemma~\ref{lem:record}.\hfill$\square$

\section{Searching for track assignments}\label{sec:dp}

Lemma~\ref{lem:reuse} is an existence result. Its proof uses both the
unknown packing and random choices. The algorithm uses only the grid
depth it supplies. For a trial height, give each dyadic cell a resource
of capacity equal to its width. A reservation fills consecutive cells
of the finest grid. A shared job uses one resource on any grid.
Overflow is one more resource. We solve this assignment problem with
small violations, then remove the violations and pack all jobs. The
only input jobs to this search are the original, unsplit jobs.

\subsection{An assignment lemma}

Fix a rational accuracy $0<\eta\le 1/20$. Each job selects one option
for its entire lifetime. Its demand on a resource is charged at all
slots of that lifetime, with zero demand at every other slot.
Let $K\ge1$ bound the original peak load. Suppose every resource
capacity $w_a$ lies in $[w_*,K]$, where $0<w_*\le\eta^2/4$. A job
has $O(r^2)$ options, each a nonnegative demand vector on the $r$
resources with every entry at most $h_j$. For some fixed $\kappa>0$,
every job of height below $\kappa w_*$ has precisely the options of
placing its height on one resource from a common nonempty subset.
An optional conflict graph on the resources specifies pairs that
cannot both have positive load at the same slot. All capacities,
heights, demands and parameters $K,w_*,\kappa,\eta$ are rational.
In this lemma $N$ includes all their encoding lengths. Feasibility
requires both the stated capacities and the conflict constraints
at every slot.

\Needspace{9\baselineskip}
\begin{lem}[Searching with conflicts]\label{lem:dp}
A deterministic algorithm either certifies that there is no feasible
assignment or returns an assignment with loads at most $(1+\eta)w_a$
at every slot on each resource $a$. At every slot the resources of
load strictly above $\eta w_a$ form an independent set in the conflict
graph. For $D=1+\up{\log_2(2n)}$ and
$P=2+KD/w_*+r+\eta^{-1}+\kappa^{-1}$ the running time is
\[
          N^{O(1)}\exp\bigl(O(r\eta^{-1}\log^2 P)\bigr).
\]
\end{lem}

\noindent
There are two reasons to split a time interval. Cutting at its midpoint
bounds recursion depth, which limits the accumulated rounding error.
A second cut near a median of the stored changes bounds the number of
changes inherited by any child. We first explain how to describe their
positions cheaply. We then show how to test a proposed description
without enumerating the jobs' individual choices.

\subsubsection{Time intervals and the positions of changes}
A region $A=[l,u]$ is a nonempty consecutive range of slots. Its
\emph{internal} jobs have their whole lifetime in $A$. At the root all jobs
are internal. A call removes one or two slots, assigns every internal job
touching a removed slot, and recurses on the nonempty remaining intervals.
Thus the jobs it inherits are exactly the jobs meeting $A$ that are not
internal to $A$. Their identities depend only on $A$. Indeed the region
is a component after removing earlier pivots. Every job meeting the
region and extending outside it must cross an earlier pivot. A job
wholly inside it has met none.

Each removed slot is a pivot for a group of newly assigned jobs live there.
If two slots are removed, assign jobs meeting both to the first group in a
fixed ordering. The load from one group on any resource is nondecreasing
up to its pivot and nonincreasing thereafter. In a child the pivot is
outside the child. A contribution from a pivot to the left is henceforth
kept in a nonincreasing profile, and one from the right in a nondecreasing
profile, even when it is constant on the child.

Set
\[
                     z=\frac{\eta w_*}{100D}.
\]
For any region form a partition of its slots into consecutive pieces
using only the inherited jobs. Give a boundary between consecutive slots
weight equal to the total height of those jobs whose activity changes
there. Each inherited job changes at most once inside the region,
and a changing job is live at the first or last slot. Thus the total
weight is at most $2K$. Starting a new piece
whenever including the next boundary would make the internal weight
exceed $z$ gives at most $1+2K/z$ pieces. Indeed each cut charges more
than $z$ to a disjoint set of boundaries, including the cut itself.
Within a piece, the true load of any subset of inherited jobs on any
resource varies by at most $z$, for any fixed options. This works
even if a job covering all of $A$ could have been assigned to
either direction on different paths. Its contribution is constant.

We use the same construction separately on each side of a fresh group's
pivot, including the pivot in each side. Use only the group's jobs.
The same piece count holds since the group has total height at most $K$.
All these partitions are computed from the original input, without
knowing any options.

\subsubsection{Describing and testing newly assigned jobs}\label{sec:fresh}
For each new group and resource, guess a step function on each side,
monotone towards the pivot and constant within each piece. Require both values at the
pivot to agree. The combined function is then unimodal.
All values are multiples of $z$ in $[0,3K]$. We allow at most
\[
                 M=4+\up{4/\eta}\up{\log_2(1+K/z)}
\]
plateaus on each side. An empty group uses the zero function and
requires no tests. Below, consider a nonempty group.

Suppose a feasible assignment is fixed and $f$ is the true group load
on a resource. On each piece let $x$ be its maximum. Round $\max(x,z)$
up to the next member (allowing equality) of $z(1+\eta/2)^i$,
$i=0,1,\ldots$, then round up to a multiple of $z$ and add $z$.
The resulting upper bound $U$ is one of our guesses and satisfies
\begin{equation}\label{eq:group}
        f(t)+z\le U(t)\le (1+\eta/2)f(t)+5z .
\end{equation}
Indeed $x\le f(t)+z$ and the maximum on the piece touching the pivot
is the pivot load on either side. The number of possible geometric
levels is at most $M$ since $\log_2(1+\eta/2)\ge\eta/4$.
The geometric rounding is used only for the existence of a guess.
The algorithm enumerates multiples of $z$ directly.

\paragraph{Testing guesses.}
We need a deterministic test with two properties. Every success gives
actual options whose loads are bounded by the guessed functions. Whenever
options satisfy the lower inequality in~\eqref{eq:group} on all resources,
the test succeeds. It need not recover those same options.

Test at the slot nearest the pivot of each plateau on each side for the
corresponding resource. These $q\le 2rM$ tests suffice by monotonicity.
Each test is a bound on a sum of demands. The distinct test slots divide
the jobs in the group into at most $b=(q+1)^2$ activity patterns at the tests, since a
lifetime picks a consecutive subsequence of the distinct slots.

Choose
\[
       \mu=\min\{\kappa w_*,\,z/(16b)\}.
\]
Every job of height below $\mu$ has the same set of eligible resources
and puts its own height on one of them. Within each pattern
collect such jobs in arbitrary order into packets, closing a packet
as soon as its weight reaches $\mu$. Every packet has weight less than
$2\mu$, and only the last per pattern may have weight below $\mu$.
A packet must choose one resource for all its members. All other jobs
remain single. Their combined number of items, including packets, is at
most $B=\up{K/\mu}+b$.

Given a witness with slack $z$, consider one pattern. List its packets
consecutively by weight, and split the same total weight into $r$ consecutive
segments equal to the witness's tiny demand on the respective resources.
Assign each packet according to its left endpoint, using half-open segments.
The weight assigned to any resource exceeds its segment length by at most
$2\mu$. This costs at most $2b\mu$ in any test. Round every item's
contribution in every test up to a multiple of $z/(4B)$, costing at most
$z/4$ more. The total cost is less than $z$. A multidimensional knapsack
table, processing items successively and storing all reachable vectors
of rounded sums not exceeding the bounds, therefore accepts this witness after
the indicated changes. Conversely, any accepting entry gives an actual
assignment satisfying all tests because every rounding was upward.
Recover options by backtracking and give each member of a packet
its chosen resource. Members of a packet can start or finish at
different times between tests. The load of the expanded group is
still monotone on each side of the pivot since every member covers
the pivot. The test at the end of a plateau nearest the pivot
therefore bounds the load on the whole plateau.

There are at most $(1+12KB/z)^q$ table entries per item. Here $K/z$,
$B$, and $q$ are polynomial in $P$ with absolute exponents. Each item
has $O(r^2)$ options. Thus testing
one guess costs $N^{O(1)}\exp(O(r\eta^{-1}\log^2 P))$ time.

\subsubsection{States and transitions}
A state consists of a region and two incoming functions per resource,
one of each monotonicity. They are nonnegative multiples of $z$, constant
within the region's inherited pieces, with at most $8rM$ changes
\emph{in total}, counted with multiplicity across functions. The root
functions are zero. Enumerate only values up to $3K$. Reject a state if the sum of its two functions
exceeds $(1+\eta)w_a$ anywhere on resource $a$.

Remove the middle slot, using the lower middle in case of a tie. If there
are incoming changes, also remove the slot immediately to the right of
a median change boundary in the multiset of all changes. The same slot
may serve both purposes. Each remaining child contains at most half of
the old changes strictly inside it. Make the groups described above and
enumerate their profiles, keeping only those passing the tests in
Section~\ref{sec:fresh}. Add the fresh profiles to the incoming ones and
check the bound $(1+\eta)w_a$ at every removed slot on every resource.

At every capacity check, both on incoming functions and at removed
slots, also check that the resources whose tested loads exceed
$\eta w_a$ form an independent set. Discard a candidate as soon as a check fails.

In each child restrict the incoming functions, adding the appropriate
side of each fresh profile to the function of the same monotonicity.
A child lies wholly on one side of each pivot. Replace each of the
resulting functions on each inherited piece of the child by its maximum
on that piece. This rounds a decreasing function to its left-end value
and an increasing function to its right-end value. It introduces no
new values and cannot increase the number of changes, since
the sampled values form a subsequence of a monotone sequence. A
child with a value above $3K$ would fail its capacity check anyway. The child
therefore has at most
\[
              (8rM)/2+2rM\le 8rM
\]
changes. The state accepts if some pair of guesses passes the tests and
all nonempty child states accept. For a single pivot use just one guess.
The procedure includes singleton regions and empty groups, using zero
profiles for empty groups. Store a successful transition and the
corresponding options when a state accepts.

\paragraph{Soundness.}
In a reconstruction starting at the zero root, the incoming functions
dominate the actual load of the inherited jobs in their respective
directions. This follows inductively from the tests for each fresh group
and upward rounding in each child. Each job receives exactly one option,
at the node where it is first assigned. At a removed slot, all live jobs
are inherited or in a fresh group. Hence the bound at that slot holds
for the reconstructed options. Every slot is eventually removed.

\paragraph{Completeness.}
Fix a feasible assignment and always guess the envelopes
in~\eqref{eq:group} for its nonempty groups. The local tests accept, even
if they return different witnesses. The recursion depends only on the
guessed envelopes. For the analysis, keep using the original feasible
assignment throughout. For each resource and direction let $F$ be the
true incoming load of that direction and $V$ the stored profile. At
depth $d$ starting at zero,
\begin{equation}\label{eq:invariant}
             F\le V\le (1+\eta/2)F+12dz.
\end{equation}
This holds at the root. Adding at most two fresh profiles costs at most
$10z$ in additive error for either direction. On a child's inherited
piece, the true sum of that direction varies by at most $z$. Taking the
maximum of the stored sum there thus costs at most $(1+\eta/2)z$
more. This proves~\eqref{eq:invariant} by induction. Only the true
loads of newly introduced groups are multiplied by $1+\eta/2$.

The middle cut gives at most $D$ levels. The total upper bound in a
resource check, including the two directions and any fresh profiles,
is at most $(1+\eta/2)w_a+(24D+10)z\le(1+\eta)w_a$.
Whenever the true tested load is zero, the upper bound is at most
$(24D+10)z\le\eta w_*$. The resources above their thresholds are
therefore a subset of the positive support of the witness at that
slot. This proves completeness for the conflict test. Soundness follows
because decreasing the tested loads preserves its conclusion.

\paragraph{Running time.}
There are $O(n^2)$ regions. For each, the pieces are determined by the
input and the two ends of the region. A change is encoded by its
function, its piece boundary and its new value. Each field has
$\poly(P)$ possibilities, as do initial values. The same bound
applies to fresh changes using the group's own pieces, since the state
determines its pivots. There are $O(rM)$ stored or guessed changes and
$M=O(\eta^{-1}\log P)$. Thus both the number of states per region and the
number of guesses per state are $\exp(O(r\eta^{-1}\log^2 P))$.
Memoization uses no record of the path to a state. A stored
continuation needs only to respect the incoming upper bounds. Any
actual parent assignment dominated by them can use this continuation. The fresh group
tests fit the same bound. All grid values and rounding tests can use
rational arithmetic of polynomial bit length. In particular,
the integer ceilings of logarithms to base two can be found by bit
lengths and one comparison. All demand sums admit a common denominator
of polynomial bit length, obtained by multiplying input denominators.
For any one table, divide by $z/(4B)$ and use integer
indices. Neither magnitudes nor denominators grow with the number
of states. This proves
Lemma~\ref{lem:dp}.\hfill$\square$

\subsection{Finding and realizing the assignment}\label{sec:ptas-alg}

The time tree, temporary copies and releases of space are only used
to prove existence. Compute the parameters from the accuracy alone,
using Section~\ref{sec:complexity} for the explicit choice of $L_0$.
For each trial height divide all input heights by the trial value.
The following steps operate on the unsplit jobs.

\paragraph{Generating options.}
Reject a trial if the peak in trial units exceeds one. Use every dyadic
cell down to width $w_{D_0}$ as a separate ordinary resource with
capacity equal to its width. Let $m'$ be the number of grid levels,
so the sum of ordinary capacities is $m'$. A reservation uses a block
of consecutive finest cells of total width in
$[(1-\alpha)h_j,h_j]$, consuming the full capacity on each. A shared
placement uses any cell of width $w$ with $h_j\le\lambda\min\{w,\alpha\}$ at demand
$h_j$. Overflow has capacity $10\alpha$ and accepts jobs with
$h_j\le\lambda\alpha$ at demand $h_j$. Every demand entry is at most
$h_j$, and each job has $O(r^2)$ options, where $r$ includes overflow.
At each slot distinct ordinary resources with
positive load must be geometrically disjoint.

The conflict graph joins distinct ordinary resources whose address
intervals intersect. The witness satisfies these constraints by
Lemma~\ref{lem:reuse}, subdividing reservations into finest cells.
Use Lemma~\ref{lem:dp} with $K=1$ and accuracy
$\theta=\alpha/(4m')$. In its notation take
$w_*=\min\{w_{D_0},\theta^2/4,\alpha\}$ and $\kappa=\lambda/2$.
Indeed every job below $\kappa w_*$ can share any ordinary resource
or use overflow, and its height is less than the finest cell width.
It has no reservation option.

\paragraph{Repairing conflicts.}
If the search certifies infeasibility, reject the trial. Otherwise,
two simultaneous reservations cannot meet, since on a common finest
cell their load would be twice its capacity. On each ordinary resource
of width $w$ remove every shared job ever present at a slot of shared
load at most $\theta w$, testing all jobs before any removal. By
Lemma~\ref{lem:repair} the removed peak is at most $2\theta w$.
Figure~\ref{fig:removal} shows why this bound has a factor of two.
At every slot of a surviving job's lifetime, the shared load
\emph{before removal} exceeded $\theta w$. Hence the total load
tested by the search exceeded $\theta w$ as well. The conflict check
therefore separates all distinct surviving cells from one another
and from reservations on other resources. A reservation on the very same finest resource
leaves at most $\theta w$ for sharing by the relaxed capacity bound,
so every shared job meeting it was removed. Add the removed jobs to overflow.
Overflow has peak at most $(1+\theta)10\alpha+2\theta m'\le12\alpha$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.45cm,y=.55cm,font=\small]
\foreach \i in {0,4} {
  \fill[navy!7] (\i,-.1) rectangle (\i+1,3.15);
}
\foreach \i in {0,...,5}
  \draw[black!28,dotted] (\i,-.1)--(\i,3.15);
\node[anchor=east] at (-.10,3.65) {slot};
\foreach \i in {1,...,5} \node at (\i-.5,3.65) {\i};
\foreach \start/\stop/\y/\name/\amount/\col/\action in
  {0/3/2.5/A/b/rust/remove,2/5/1.5/B/b/rust/remove,1/4/.5/C/2b/teal/keep}{
  \node[anchor=east] at (-.10,\y) {group $\name$};
  \filldraw[draw=\col,fill=\col!14] (\start,\y-.4) rectangle (\stop,\y+.4);
  \node[\col] at ({(\start+\stop)/2},\y) {$\amount$};
  \node[anchor=west,\col] at (5.1,\y) {\action};
}
\node[anchor=east] at (-.1,-.68) {shared load};
\foreach \i/\val in {1/b,2/3b,3/4b,4/3b,5/b}
  \node at (\i-.5,-.68) {$\val$};
\end{tikzpicture}
\caption{Repair on a track of width $w$, with $b=\theta w$. Each bar
represents jobs with the same lifetime and gives their total height.
The shared load is at most $b$ in slots 1 and 5. Removing every job
present in either slot moves load $2b$ to overflow at slot 3.}
\label{fig:removal}
\end{figure}

\paragraph{Recovering addresses.}
Stretch the entire ordinary address line by the factor
$S=(1+\alpha)^2/(1-\alpha)$. A reservation now has width at least
$S(1-\alpha)h_j\ge h_j$, so put its job at the bottom of the stretched
interval. For a shared cell of width $w$ use the small-job bound with
$B=(1+\theta)w$ and accuracy $\alpha$. Its jobs fit in the stretched
cell since $(1+\alpha)(1+\theta)w\le S w$. Use the same bound for
overflow with $B=12\alpha$ above the ordinary memory. In the cell each job has height at most $\lambda w$.
In overflow even the removed shared jobs have height at most
$\lambda\alpha$. Thus both applications meet the maximum-height
condition. Each job has one fixed address
throughout its lifetime, and the total height in trial units is at most
\[
 \frac{(1+\alpha)^2}{1-\alpha}+12\alpha(1+\alpha)\le1+\varepsilon .
\]

Indeed $\alpha\le1/100$ gives $(1+\alpha)^2/(1-\alpha)\le1+4\alpha$
and $12\alpha(1+\alpha)\le13\alpha$, while $17\alpha\le\varepsilon$.

\paragraph{Finding the trial height.}
Clear the height denominators by a common multiple of polynomial bit
length. With integer heights, flooring all bottom addresses preserves
every required separation, so the optimum is an integer. Maintain
integers $\ell<u$ with $\ell<\OPT$ and a packing of height at most
$(1+\varepsilon)u$. Initially $\ell=0$, $u=\sum_jh_j$, and stacking
the jobs gives the packing. While $u-\ell>1$, test
$H=\lfloor(\ell+u)/2\rfloor$. On failure, set $\ell=H$ since
Lemmas~\ref{lem:reuse} and~\ref{lem:dp} imply $H<\OPT$. On success,
set $u=H$ and store the new packing, even if $H<\OPT$.
At termination $u=\ell+1\le\OPT$. This argument needs no monotonicity
of the test. Floor the addresses in integer units and undo the scaling.

\subsection{Dependence on the accuracy}\label{sec:complexity}

Write $a=1/\alpha=\Theta(1/\varepsilon)$ and $E=a^2\log(2a)$.
We give the parameter choices to show that no exponent of the input
length depends on $a$. Appendix~\ref{app:smalljobs} gives
$1/\lambda=O(a^7)$. Take the largest permitted $\beta$ and the
smallest permitted $G$. Then $k=O(a^2)$ and
$G,M,1/\rho,1/\beta,1/\zeta$ are polynomial in $a$. Iterating the
recurrence in Lemma~\ref{lem:stop} gives $M_1\le2^{O(E)}$.
Take $L_0$ to be the least power of two at least
$\tau^{-2}(1+\up{\log_2(1+4M_1/\tau)})$. It is polynomial in $a$.

Equations~\eqref{eq:resolution} and~\eqref{eq:grid} now give
$J\le 2^{O(E)}$ and
$\log_2(w_{i-1}/w_i)\le O((J+1)\log(2a))\le2^{O(E)}$.
Indeed $w_{i-1}/s_i$ is polynomial in $a$ and each of the $J-1$
refinements multiplies the reciprocal width by $1/\beta$.
Over all $D_0$ levels the grid depth
$m'-1=\log_2(1/w_{D_0})$ is still bounded by $2^{O(E)}$.

There are $r=2^{m'}$ resources including overflow, with
$1/\theta=4am'$. In Lemma~\ref{lem:dp}, $\log P$ is bounded by
$2^{O(E)}+O(\log\log(4n))$. The demand vectors, dyadic endpoints and
conflict graph can all be written explicitly using
$2^{2^{O(E)}}N^{O(1)}$ bits. Including their construction and the
polynomial number of trials, the running time is at most
\[
 N^{O(1)}\exp\bigl(A(1+\log\log(4n))^2\bigr),
          \qquad A=2^{2^{O(E)}} .
\]
Since $(1+\log x)^2=O(\sqrt x)$ for $x\ge1$, the exponent is at most
$O(A^2)+O(\log(4n))$. This gives the stated triple exponential
dependence and completes the proof of Theorem~\ref{thm:eptas}.

\section{A simpler scheme with a fixed partition}\label{sec:qptas}

We prove Theorem~\ref{thm:qptas} to isolate the cost of keeping the
same tracks throughout time. All tracks now have disjoint interiors
as in Figure~\ref{fig:tracks}, so the conflict graph has no edges.
We can dispense with the time tree and choose a resolution in each
band by a single concentration argument. The price is a number of
resources that grows with $n$.

Let $\eta$ be the largest power of two at most $\varepsilon/20$.
Use the small-job constant $\lambda=\lambda(\eta)$ of
Section~\ref{sec:structure}.

\subsection{Choosing tracks and bounding the overflow}\label{sec:bands}

For a trial height $H$, measure heights in units of $H/K$, so the target
height becomes $K$. In the rest of the proof $h_j$ denotes the rescaled
height. Reject the trial if peak load exceeds $K$. Take
\[
 m=\up{1/\eta},\qquad
 K=\max\left\{\up{1/\lambda},\,\up{2\eta^{-2}}\up{\log_2(4n)}\right\}.
\]
Choose a fixed reciprocal power of two $p_1\le\eta^2/4$ and a fixed integer
$Q>2/(\eta\lambda)$. Put $p_i=p_1Q^{1-i}$ for $1\le i\le m$ and
$w_* = p_m$. Partition $[0,K)$ into $K$ unit bands. In each band choose
one $p_i$ and divide the band into tracks of that width. There are
$m^K=n^{O_\varepsilon(1)}$ choices up to a constant depending on $\varepsilon$.
Each choice gives $r-1\le K/w_*$ ordinary tracks. The $r$th resource is
overflow. Ordinary capacities are their widths $w_a$, and overflow has
capacity $w_r=4\eta K$. All capacities are at least $w_*$.

\paragraph{Options.}
Each job must select one option for its whole lifetime. The demand on
each resource is zero outside the selected resources.
\begin{enumerate}
\item A \emph{reservation} uses a consecutive block of ordinary tracks whose
total width is in $[(1-\eta)h_j,h_j]$. Its demand on each such track is
the full width of that track.
\item A \emph{shared placement} uses one ordinary track $a$ with
$h_j\le\lambda w_a$ and has demand $h_j$ there.
\item An \emph{overflow placement} is allowed if $h_j\le\eta$ and has
demand $h_j$ on resource $r$.
\end{enumerate}
In particular every individual demand is at most $h_j$. At this stage
we impose only an upper bound on the sum of live demands on each resource.

\begin{lem}\label{lem:structure}
If a packing of height $K$ exists, some choice of tracks admits options
whose loads never exceed the capacities.
\end{lem}
\begin{proof}
Fix such a packing. For a job crossing a unit-band boundary in its vertical
interior, use overflow if $h_j<\eta$. At any slot the cost is at most $\eta K$,
since at most one live job crosses each boundary. Otherwise round both
vertical endpoints inward to the grid of width $p_1$. The loss is at most
$2p_1\le\eta h_j$. Every finer mesh respects this grid, so the result is
a legal reservation.

For a job wholly in a band of mesh $p_i$, reserve the inward-rounded
block if $h_j\ge 2p_i/\eta$. If $h_j\le\lambda p_i$, use the single track
containing the original interval, or overflow if the interval crosses a
track boundary. At a fixed slot the latter crossings cost at most
$\lambda$ per band. Each remaining job has height in the open interval
\[
                 (\lambda p_i,\, 2p_i/\eta).
\]
Send it to overflow. All jobs sent there have height at most $\eta$.
Reservations and shared placements respect the ordinary capacities because
they are supported by the original disjoint vertical intervals.

Choose the mesh indices independently and uniformly. At a fixed slot, let
$X_b$ be the total intermediate height in band $b$. The $m$ open intervals
are disjoint by the choice of $Q$. Thus $0\le X_b\le1$ and
$\mathbb E X_b\le 1/m\le\eta$. Hoeffding's inequality gives
\[
       \Pr\left[\sum_b X_b>2\eta K\right]\le e^{-2\eta^2K}.
\]
The union bound over $T\le 2n$ slots is less than one. The same mesh vector
therefore bounds the total overflow at every slot by
$(\eta+\lambda+2\eta)K\le4\eta K$. Enumeration makes the algorithm deterministic.
\end{proof}

For each choice of meshes, apply Lemma~\ref{lem:dp} with no conflict
edges and $\kappa=\lambda/2$. Every job below $\kappa w_*$ is eligible
for all shared placements and for overflow, and has no reservation
option. If no mesh succeeds, the trial height is below the optimum
by Lemmas~\ref{lem:structure} and~\ref{lem:dp}. The integer search
of Section~\ref{sec:ptas-alg} therefore applies.

\subsection{Recovering contiguous addresses}\label{sec:repair}

A successful call to Lemma~\ref{lem:dp} ensures that two reservations
using the same track cannot overlap in time, since $2>1+\eta$. At any
slot with a reservation on track $a$, the shared load there is at most
$\eta w_a$. A shared job meeting a reservation cannot simply change
its address for that slot. We remove it for its entire lifetime.

By Lemma~\ref{lem:repair} with the reserved slots as the marked
set, the removed jobs from track $a$ have peak at most $2\eta w_a$.

Add these jobs to overflow. Its new peak load is at most
$(1+\eta)4\eta K+2\eta K\le7\eta K$, and each job in it has height
at most $\eta\le\lambda(7\eta K)$ by our choice of $K$. The small-job
theorem packs this family in height $(1+\eta)7\eta K$.

Expand the widths of all ordinary tracks by a common factor
$S=(1+\eta)^2/(1-\eta)$. On each track the remaining shared jobs have
peak load at most $(1+\eta)w_a$ and maximum height at most $\lambda w_a$.
They fit in height $(1+\eta)^2w_a$ by the same theorem. A reserved block
of original width at least $(1-\eta)h_j$ now has room for the original
job at its bottom. No shared job overlaps it in time on any constituent
track. This gives fixed addresses for all jobs in total height at most
\[
         \left(\frac{(1+\eta)^2}{1-\eta}+7\eta(1+\eta)\right)K
         \le (1+\varepsilon)K .
\]

For the meshes in Section~\ref{sec:bands}, $w_*$ is constant for fixed
accuracy, $r=O_\varepsilon(\log(2n))$ and $P=O_\varepsilon(\log^2(2n))$.
Substitution into Lemma~\ref{lem:dp}, including the mesh enumeration
and the polynomial number of trials, proves Theorem~\ref{thm:qptas}.

\section{Conclusion}

The EPTAS assigns each job to a fixed block, even though its analysis
allows a long job to change tracks temporarily. The large running time
comes from two steps. The spatial argument needs many resolutions to
control endpoint variation and density. The search then represents
each cell at every resolution by a separate resource. Can one exploit
the nesting of dyadic cells to avoid this second cost?

\section*{Use of artificial intelligence}
OpenAI Codex was used to develop the approximation algorithms,
construct and check mathematical arguments, search for prior work,
and write and revise the manuscript and its figures. Additional
Codex agents examined the proofs for counterexamples, checked the
parameter choices, and reviewed the use of earlier results.
Finite tests covered selected local inequalities and boundary cases.
The proof has not been formalized in a proof assistant.

\clearpage
\appendix

\section{The small-job bound for rational inputs}\label{app:smalljobs}

We detail the special case of Theorem~16 of Buchsbaum et al.~\cite{bkkrt}
used here. For each fixed rational
$0<\eta\le 1/20$ there is a rational $0<\lambda\le\eta$ such that
jobs of peak load at most $B$ and maximum height at most $\lambda B$
can be packed deterministically in height $(1+\eta)B$ in polynomial
time. In the iteration on p.~562 of~\cite{bkkrt} we must take
\emph{peaks} before absorbing the maximum job height into the load.
It can exceed the load at an individual slot.

A box is a job with a stored packing of its contents. Its lifetime
contains the lifetime of every member. A unit row of a box may hold
several jobs with disjoint lifetimes. Thus the box height need only
accommodate the stored packing. An address for the box gives
addresses for all its contents by translation. Write $L_X(t)$ for the
load of a family $X$ at slot $t$ and use base-two logarithms.

\paragraph{Unit jobs.}
Fix an integer box height $H\ge1$ and $0<\mu\le 1/16$. Put
$d=\up{1/\mu}$ and $a=2Hd^2$. For unit jobs $Y$ live at a common
slot $v$, the construction of Lemma~1 of~\cite{bkkrt} boxes a subset
$Y'$ leaving at most $a$ jobs. At each slot the boxes have load at
most $L_{Y'}(t)+4\mu L_Y(t)$. We recall the argument with integer
group sizes to make the constants effective.

Leave out the $Hd^2$ earliest starters and then the $Hd^2$ latest
finishers among the rest, always taking all remaining jobs if fewer
are available. From $Y'$ repeatedly take a strip of $Hd$ earliest
starters followed by a strip of $Hd$ latest finishers, truncating
the last strip. Within the first kind sort by decreasing finish,
within the second by increasing start. Make each consecutive group
of $H$ in that order a height-$H$ box spanning its jobs, padding
the last group if needed.

At $t\le v$ a box is live exactly when some member has started.
Only one strip of the first kind can contain both started and
unstarted jobs. In each strip of the second kind at most one group
can be mixed. If $q$ strips of the second kind meet $t$, the excess
over $L_{Y'}(t)$ is thus at most $Hd+qH+H$, including padding.
Whenever a box is live, all the initially omitted earliest starters
and at least $\max\{q-1,0\}$ full strips of the first kind are live
at $t$, by the order of extraction. Hence
\[
 Hd+qH+H\le (4/d)\bigl(Hd^2+\max\{q-1,0\}Hd\bigr)
              \le 4\mu L_Y(t).
\]
For $t\ge v$ exchange starts with finishes and the two strip types.
The same lower bound with $q-1$ still holds since the strips alternate.

For an arbitrary nonempty family $X$ of unit jobs we use the following
slot version of Theorem~2 of~\cite{bkkrt}. Start with the whole slot
range and no free rows. In a recursive call each inherited row is
free on one nonempty subinterval of the current range. Mark the slot
just to the right of each change in availability of any such row.
If no mark hits a current job, add one slot of a current job.
This last convention guarantees progress even with no internal
endpoints. Let $p$ be the number of marks.

Take the median mark, group all current jobs containing it, and repeat
on either side with the remaining marks and jobs. Ignore jobs missing
all marks for now. Apply the common-slot construction to each group, retaining
its boxes permanently. At a slot at most one group per median depth
can contribute, so the unboxed jobs from these groups have peak
$u\le a\up{\log(p+1)}$. Color these jobs greedily in start order in
$u$ rows. Use inherited rows free throughout the range first, then
create the minimum number of new height-$H$ boxes spanning the range
to supply the deficit.

Remove all marked slots and recurse on the remaining ranges containing
unassigned jobs. In a child, an unused inherited row is everywhere free
or everywhere occupied. In each of the $u$ used rows every newly placed
job meets a mark outside the child, so their union there is a prefix
and a suffix, either possibly empty. Pass down the free intervals,
omitting empty ones. Thus at most $u$ rows are partly free and the
child has at most $2u+1$ marks.

Put $U=8a\up{\log(8a)}$. Since $a\up{\log(2U+2)}\le U$ and the root has
one mark, induction gives $u\le U$. At most $U$ incoming rows are
partly free by the bound at the parent. If at least $2U$ rows arrive,
at least $U$ are free throughout, so none are created. Otherwise fewer
than $U+H$ new rows suffice. Hence at most $3U+H$ rows are available
before placement in any call. At a fixed slot follow its chain of calls.
Every row of a spanning box live there is either used by a job live
there or still free in the last call. Indeed a row free at that slot
is passed to the next call on the chain whenever such a call exists. Summing the common-slot bounds on
the disjoint groups and charging these free rows once gives
\[
 L_{\rm boxes}(t)\le (1+4\mu)L_X(t)+2^{10}H\mu^{-2}\log(H/\mu).
\]
Here $a\le8H\mu^{-2}$ and $\up{\log(8a)}\le 4\log(H/\mu)$, which
bound $3U+H$ by the additive term. Each call processes at least one
job and children have disjoint job sets.

\paragraph{Integer heights.}
Let $H$ be a positive integer and take $0<\mu\le1/16$.
Suppose the heights are positive integers with $h_{\min}\le h_j\le\mu H$. As in Corollary~15 of~\cite{bkkrt},
round each height to $b=\lfloor(1+\mu)^i\rfloor$ for the least $i$
with $(1+\mu)^i\ge h_j$. Apply the unit construction to each class
with box height $q=\lfloor H/b\rfloor$, multiply heights back by $b$
and pad each box to $H$. Padding costs a factor
$H/(bq)\le 1/(1-\mu(1+\mu))\le 1+2\mu$, in addition to the rounding
factor $1+\mu$. Since $\log(1+\mu)\ge\mu$, there are at most $2\mu^{-1}\log(H/h_{\min})$ classes and
$\log(q/\mu)\le 2\log(H/h_{\min})$. Summing gives the convenient bound
\begin{equation}\label{eq:smallbox}
 L_{\rm boxes}(t)\le (1+10\mu)L_X(t)
     +2^{13}H\mu^{-4}\log^2(H/h_{\min}).
\end{equation}

\paragraph{Raising the minimum height.}
Let $M$ be the maximum height and $L$ the current peak. Fix
$\xi=1/\up{2^{20}/\eta}$. Put $r=M/h_{\min}$ and $s=\up{\log r}$.
Using the ceiling keeps the arithmetic rational. While $s^2\ge1/\xi$,
set $\mu=\xi/s^2$ and $H=\up{\mu^5M/s^2}$. We have $\mu\ge s^{-4}$
and $s^{26}\le\sqrt r$, since $s\ge1024$ and $r>2^{s-1}$.
Thus $\mu^5M/s^2\ge1$ and $H\le 2\mu^5M/s^2\le M$.
Since $\mu H\ge M/s^{26}\ge M/\sqrt r\ge h_{\min}$,
the family of jobs of height at most $\mu H$ is nonempty.
Replace that family by its boxes.
The new minimum is at least $\mu H$ and the maximum stays $M$, giving
$r'\le s^2/\mu^6\le s^{26}\le\sqrt r$.
By~\eqref{eq:smallbox}, the new load is at most
$(1+10\mu)L_X(t)+2^{14}\mu M$ for the whole current family $X$.
Taking maxima and using $M\le L$ gives $L'\le(1+16400\mu)L$.
Recompute $r,s$ after each step. Since $s'\le\up{s/2}\le3s/4$
and the last $\mu$ is at most $\xi^2$, the sum of the $\mu$'s is
at most $3\xi^2$. The accumulated peak factor is at most
$\exp(49200\xi^2)\le 1+10^5\xi^2$.

Finally use~\eqref{eq:smallbox} on all remaining jobs with
$H=M/\xi$ and $\mu=\xi$. Now $\log^2(r/\xi)\le4/\xi$.
Greedily color the equal-height boxes and unpack them recursively.
For original peak $L_0$ this gives height
at most $(1+12\xi)L_0+2^{15}M/\xi^6$, using
$(1+10\xi)(1+10^5\xi^2)\le 1+12\xi$.

\paragraph{Rational inputs and cost.}
With $\lambda_0=\eta\xi^6/2^{18}$ the last bound is
at most $(1+\eta/3)B'$ whenever $L_0\le B'$ and $M\le\lambda_0 B'$.
Set $\lambda=\lambda_0/2$. For $n\ge1$ jobs round heights up
in units of $\lambda B/n$. Since $h_j\le\lambda B$, the maximum
rounded integer height is at most $n$. In original units the
rounded peak is at most $B'=(1+\lambda)B$ and the maximum height is
at most $2\lambda B=\lambda_0 B$. Multiply the computed addresses
by $\lambda B/n$ and restore each original height. This gives a
packing of height at most $(1+\eta/3)B'\le(1+\eta)B$.

Discard empty boxes, so the job count never increases over the
$O(1+\log\log(2M))$ iterations. In the new units $M\le n$,
$H\le M/\xi$ and $\mu^{-1}=O_\eta(\log^2(2n))$. Thus all row counts
are polynomial, and the powers used for rounding have polynomial
bit length and can be computed exactly by rational multiplication.
The reciprocal of $\lambda$ and all factors depending on the accuracy
in this procedure are polynomial in $1/\eta$.

\end{document}